\documentclass[11pt]{amsart}
\usepackage{amssymb,booktabs}
\usepackage[margin=1.0in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\Rsp}{\mathcal{R}}
\newcommand{\free}{\ast}

\title[Arrangements of eight lines in the affine plane]{The number of arrangements of eight lines in the affine plane}
\author{Shankar Sivarajan}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\smallskip
  \begingroup\centering\footnotesize
  Department of Computational Medicine and Bioinformatics\\
  University of Michigan, Ann Arbor, MI, USA\\
  \href{mailto:sivarajn@umich.edu}{\texttt{sivarajn@umich.edu}}\par
  \endgroup}
\makeatother

\begin{document}

\begin{abstract}
We prove that there are exactly $4\,132\,609$ combinatorial types of arrangements of eight lines in the affine plane, and that this is also the number of equivalence classes under continuous deformation (preserving parallelism and concurrency) and reflection. The proof has three parts, all computer-assisted and carried out in exact arithmetic. First, there are $4\,134\,940$ combinatorial types of arrangements of eight pseudolines with a line at infinity, forming $461\,054$ families under change of the line at infinity. Second, $2331$ of these types, in $274$ families, are not stretchable, each ruled out by a biquadratic final polynomial; the remaining $4\,132\,609$ are stretchable, $4\,132\,604$ with rational coordinates and five only over $\Q(\sqrt5)$. These counts agree with the catalogs of Finschi and Fukuda and of Fukuda, Miyata, and Moriyama, and the number of types agrees with the value announced by Xia. Third, the two notions agree because the realization space of every realizable oriented matroid of rank three on at most nine elements is connected. This was previously known for uniform oriented matroids by a theorem of Richter; we prove it in full generality in an appendix.
\end{abstract}

\maketitle

\section{Introduction}

How many different pictures can be drawn with $n$ lines in the plane? The lines may be parallel, and any number of them may pass through one point. The answer depends on when two pictures are considered the same. The \emph{combinatorial type} of an arrangement records which lines are parallel and, for each line, the order of its intersection points with the others together with which lines pass through each point, up to relabeling the lines and reflecting the plane (Definition~\ref{def:type} and Section~\ref{sec:enum}). The numbers of types of arrangements of $n=0,\dots,7$ lines are
\[
1,\ 1,\ 2,\ 4,\ 9,\ 47,\ 791,\ 37\,830,
\]
by Propositions~\ref{prop:enum} and~\ref{prop:real} below, in agreement with the catalog of Finschi and Fukuda~\cite{Finschi,FinschiFukuda}, which leaves out the empty arrangement for $n=0$ and the arrangement of $n$ parallel lines for each $n\ge1$. A finer notion asks for a continuous deformation of one arrangement into the other, or into its mirror image, along which the parallel pairs and the points of concurrency do not change. This is the notion used in the On-Line Encyclopedia of Integer Sequences, where the numbers above are the known terms of sequence A241600~\cite{OEIS}; for at most seven lines the two notions give the same count (Section~\ref{sec:proof}).

\begin{theorem}\label{thm:main}
\begin{enumerate}
\item[(a)] There are exactly $4\,132\,609$ combinatorial types of arrangements of eight lines in the affine plane.
\item[(b)] Any two arrangements of eight lines of the same type are equivalent: one can be deformed into the other or into its mirror image. Hence $4\,132\,609$ is also the number of arrangements of eight lines up to deformation and reflection.
\end{enumerate}
\end{theorem}

Part~(a) is a finite enumeration together with a decision about each candidate, and it is the subject of the main text. Part~(b) is of a different nature: it amounts to the connectivity of certain semialgebraic sets (Theorem~\ref{thm:connected} below), which is proved in the appendix. It is what makes $4\,132\,609$ the next term of A241600.

An arrangement of $n$ lines in the affine plane, together with the line at infinity, is an arrangement of $n+1$ lines in the projective plane, and by duality a configuration of $n+1$ points, one of which is marked. Its combinatorial type is recorded by an oriented matroid of rank three on $n+1$ elements~\cite{BLSWZ}. Finschi and Fukuda~\cite{Finschi,FinschiFukuda} generated all oriented matroids of this size; for $n=8$ their catalog contains $4\,134\,939$ types, which, together with the arrangement of eight parallel lines, gives the upper bound $4\,134\,940$. Not every oriented matroid on nine elements comes from points in the plane: Fukuda, Miyata, and Moriyama~\cite{FMM} showed that, up to isomorphism and reorientation, $274$ of the $461\,053$ simple oriented matroids of rank three on nine elements are not realizable, each by a biquadratic final polynomial, and realized the other $460\,779$. Xia~\cite{Xia} announced that there are $4\,132\,609$ combinatorial types of arrangements of eight lines, noting that this gives a lower bound on the number of arrangements up to deformation; equality holds if each type has a connected realization space, which had remained open. Forcey~\cite{Forcey} poses the related open problem of determining the smallest number of lines at which the two notions differ.

That realization spaces can be disconnected is the failure of the isotopy conjecture, a consequence of Mn\"ev's universality theorem~\cite{Mnev}. The smallest examples known are configurations of $13$ points due to Tsukamoto~\cite{Tsukamoto}, after examples with $14$ points by Suvorov~\cite{Suvorov} and Richter-Gebert~\cite{RichterGebert}. In the other direction, Richter~\cite{Richter} proved that every realizable uniform oriented matroid of rank three on at most nine elements has a connected realization space, and Tsukamoto~\cite{Tsukamoto} states that realization spaces are contractible for oriented matroids of rank three on fewer than nine elements. The configurations dual to arrangements of eight lines have nine points and are mostly not uniform. The following theorem settles this case.

\begin{theorem}\label{thm:connected}
The realization space of every realizable oriented matroid of rank three on at most nine elements, that is, the set of all configurations of vectors in $\R^3$ with a given table of signs of determinants, is connected.
\end{theorem}

Part~(b) of Theorem~\ref{thm:main} follows from Theorem~\ref{thm:connected}. For part~(a) we do not rely on the catalogs cited above: we enumerate the types independently by sweeping (Section~\ref{sec:enum}), realize them or prove them nonrealizable (Section~\ref{sec:real}), and obtain the same counts. Section~\ref{sec:setup} fixes the definitions and shows that connectivity suffices for the number of types to equal the number of arrangements up to deformation, and Section~\ref{sec:proof} contains the proof of Theorem~\ref{thm:main} and a remark on sequence A241600. The proof of Theorem~\ref{thm:connected} is given in Appendix~\ref{sec:conn}; it uses the lists of Sections~\ref{sec:enum} and~\ref{sec:real} and Lemma~\ref{lem:sqrt5}, and nothing in the main text depends on its methods. All computations on which the proofs rest are carried out in exact arithmetic, over the integers, the rationals, or $\Q(\sqrt5)$. Code, data, and certificates accompanying this paper are available at \url{https://github.com/shankarsivarajan/lines-affine-plane}.

\section{Arrangements, types, and realization spaces}\label{sec:setup}

\subsection{Arrangements and configurations}
An \emph{arrangement} is a finite set of distinct lines in $\R^2$. We write the line $\{ax+by+c=0\}$ as the vector $\ell=(a,b,c)\in\R^3$, determined up to a nonzero factor; the vector $e_3=(0,0,1)$ stands for the line at infinity. A labeled arrangement $(L_1,\dots,L_n)$ gives a configuration of $n+1$ vectors $(\ell_1,\dots,\ell_n,e_3)$, no two of which are proportional. For vectors $v_i\in\R^3$ we write $[ijk]=[v_iv_jv_k]$ for the determinant of the matrix with columns $v_i,v_j,v_k$. Then $[i\,j\;n{+}1]=0$ if and only if $L_i$ and $L_j$ are parallel, and for $i,j,k\le n$ the bracket $[ijk]$ vanishes if and only if $L_i$, $L_j$, and $L_k$ pass through a common point or are parallel, that is, have a common point in the projective plane.

A \emph{sign table} on a finite set $E$ is an alternating map $\chi\colon E^3\to\{+,0,-\}$. The table of a configuration $v\in(\R^3)^E$ is $\chi_v(i,j,k)=\sgn[v_iv_jv_k]$. A \emph{reorientation} of $\chi$ by $s\in\{\pm1\}^E$ is the table $(s\chi)(i,j,k)=s_is_js_k\,\chi(i,j,k)$; it is the table of the configuration $(s_iv_i)$. Reorientation by $s=(-1,\dots,-1)$ replaces $\chi$ by $-\chi$. We call $\chi$ \emph{simple} if it is not identically zero and for all $i\ne j$ there is $k$ with $\chi(i,j,k)\ne0$; the table of a configuration is simple if and only if the vectors are nonzero and span $\R^3$, with no two proportional. The \emph{realization space} of $\chi$ is
\[
\Rsp(\chi)=\{v\in(\R^3)^E:\chi_v=\chi\},
\]
and $\chi$ is \emph{realizable} if $\Rsp(\chi)$ is nonempty. A simple realizable sign table (up to global sign) is the chirotope of a simple oriented matroid of rank three, and a reorientation class of such tables corresponds to such an oriented matroid up to reorientation~\cite[Section~3.5]{BLSWZ}.

\begin{definition}\label{def:type}
The \emph{labeled type} of a labeled arrangement $(L_1,\dots,L_n)$ is the reorientation class of the table of $(\ell_1,\dots,\ell_n,e_3)$, which does not depend on the choice of the vectors $\ell_i$. Two arrangements have the same \emph{type} if their lines can be labeled so that the labeled types agree.
\end{definition}

The mirror image of an arrangement has the same type: the reflection $(x,y)\mapsto(-x,y)$ acts on the vectors of lines by $M=\mathrm{diag}(-1,1,1)$, which fixes $e_3$ and replaces the table $\chi$ by $-\chi$.

\begin{definition}\label{def:equiv}
A \emph{deformation} is a continuous path $t\mapsto(L_1(t),\dots,L_n(t))$ of labeled arrangements, in the topology of the vectors $\ell_i$ up to scale, along which the set of triples $\{i,j,k\}$ with $[ijk]=0$ is constant; here $i,j,k$ range over $1,\dots,n+1$, so that the pairs of parallel lines and the triples of concurrent lines do not change. Two arrangements are \emph{equivalent} if, after a suitable labeling of their lines, one of them can be deformed into the other or into the mirror image of the other. We write $a(n)$ for the number of equivalence classes of arrangements of $n$ lines.
\end{definition}

Along a deformation the vectors $\ell_i(t)$ can be chosen continuously, the nonzero brackets do not change sign, and so the labeled type is constant. Hence equivalent arrangements have the same type, and
\begin{equation}\label{eq:lower}
a(n)\ \ge\ \#\{\text{types of arrangements of $n$ lines}\},
\end{equation}
with equality if and only if any two arrangements of the same type are equivalent.

\subsection{From connectivity to deformations}
The group $\GL_3^+(\R)$ of matrices of positive determinant acts on $\Rsp(\chi)$, and so does the group $\R_{>0}^E$ of positive scalings of the vectors.

\begin{proposition}\label{prop:bridge}
Let $(L_i)$ and $(L'_i)$ be labeled arrangements of $n$ lines with the same labeled type, and let $\chi$ be the table of $(\ell_1,\dots,\ell_n,e_3)$. If $\chi=0$ or $\Rsp(\chi)$ is connected, then the two arrangements are equivalent in the sense of Definition~\ref{def:equiv}.
\end{proposition}

\begin{proof}
If $\chi=0$, all lines of both arrangements are parallel; rotating each arrangement so that its lines are horizontal, say $y=c_1<\dots<c_n$ and $y=c'_1<\dots<c'_n$, and interpolating the intercepts linearly shows that they are equivalent as unlabeled arrangements. Assume $\chi\ne0$; then $\chi$ is simple. Let $\chi'$ be the table of $(\ell'_1,\dots,\ell'_n,e_3)$. By assumption, $\chi'=s\chi$ for some $s\in\{\pm1\}^{n+1}$. Replacing $s$ by $-s$ if necessary, we may assume $s_{n+1}=1$ at the cost of having $\chi'=\pm s\chi$; replacing $\ell'_i$ by $s_i\ell'_i$, we obtain $\chi'=\pm\chi$; and replacing $(L'_i)$ by its mirror image if the sign is negative, we obtain $\chi'=\chi$. So $v=(\ell,e_3)$ and $v'=(\ell',e_3)$ both lie in $\Rsp(\chi)$. This set is semialgebraic and connected, hence path connected~\cite[Theorem~2.4.5 and Proposition~2.5.13]{BCR}; let $\gamma$ be a path in it from $v$ to $v'$, with last component $\gamma_{n+1}(t)\ne0$. The map $h\mapsto h^{-1}e_3$ from $\GL_3^+(\R)$ to $\R^3\setminus\{0\}$ is a locally trivial fibration, so there is a path $h(t)$ in $\GL_3^+(\R)$ with $h(0)=1$ and $h(t)\gamma_{n+1}(t)=e_3$ for all $t$. Then $h(t)\gamma(t)$ is a path in $\Rsp(\chi)$ whose last component is $e_3$; since $\chi$ is simple, its first $n$ components are the vectors of $n$ distinct lines, and the vanishing brackets along the path are those of $\chi$. It is a deformation from $(L_i)$ to the arrangement with vectors $h(1)\ell'_i$. Finally, $h(1)$ lies in the stabilizer of $e_3$ in $\GL_3^+(\R)$, which consists of the matrices $\left(\begin{smallmatrix}B&0\\ r&1\end{smallmatrix}\right)$ with $\det B>0$ and is connected; a path from $h(1)$ to the identity in this stabilizer gives a deformation from the arrangement with vectors $h(1)\ell'_i$ to $(L'_i)$.
\end{proof}

A bijection $\pi\colon E\to E'$ and a reorientation $s$ induce a homeomorphism between $\Rsp(\chi)$ and the realization space of the relabeled and reoriented table. We call the set of all relabelings of reorientations of a sign table on $E$ a \emph{family}; for a simple realizable table it corresponds to a simple realizable oriented matroid of rank three up to isomorphism and reorientation. In terms of arrangements, a family consists of the types obtained from one arrangement of $|E|$ lines in the projective plane by choosing each of its lines in turn as the line at infinity, and in this form the notion is also used for arrangements of pseudolines in Section~\ref{sec:enum}. Connectivity of the realization space is a property of the family.

\begin{corollary}\label{cor:bridge}
If the realization space of every realizable simple sign table on $n+1$ elements is connected, then $a(n)$ is the number of types of arrangements of $n$ lines.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:bridge}, two arrangements of the same type are equivalent after a suitable labeling, so equality holds in~\eqref{eq:lower}.
\end{proof}

\section{Enumeration of types}\label{sec:enum}

Rotate an arrangement of $n$ lines (and optionally reflect it) so that no line is vertical, and label the lines $1,\dots,n$ by increasing slope, parallel lines from top to bottom. We call such a position of the arrangement a \emph{frame}. The \emph{structure} of the arrangement in this frame consists of the sizes of the classes of parallel lines, in the order of their slopes, and, for each line, the list from left to right of its intersection points, each given as the set of lines through it. The structure determines the table $\chi$ of the arrangement in this labeling, with all vectors of the form $(m_i,-1,q_i)$, and conversely. Two arrangements have the same type if and only if they have the same structure in suitable frames. To see this, let the table of $(\ell'_1,\dots,\ell'_n,e_3)$ be a reorientation by $s$ of the table of $(\ell_1,\dots,\ell_n,e_3)$ with $\ell_i=(m_i,-1,q_i)$, where we may assume $s_{n+1}=1$ after passing to the mirror image. The brackets $[i\,j\;n{+}1]$ are the determinants of the normals of the lines, so the normals of the vectors $s_i\ell'_i$ have the same pairwise orientations as the vectors $(m_i,-1)$. Parallel lines receive equal, rather than opposite, directions because their brackets with a third line agree (if all lines are parallel, the table is zero and there is one structure). Hence the directions of these normals lie in a half-open interval of length $\pi$, so the normals lie in an open half-plane, and a rotation of the plane brings the vectors $s_i\ell'_i$ to positive multiples of vectors $(m'_i,-1,q'_i)$ with the same table, and thus the same structure. A nonempty arrangement with $c$ classes of parallel lines has $4c$ frames up to changes that do not affect the structure: the $2c$ intervals of directions for the vertical, and the mirror image. The smallest structure over all frames, in a fixed total order, is a canonical form of the type.

Sweeping a vertical line from left to right across the arrangement turns the structure into a \emph{sweep word}: the lines cross the sweep line in the order $1,\dots,n$ from top to bottom at the far left, and each intersection point reverses a block of consecutive lines. Abstractly, a sweep word is a sequence of reversals of blocks of at least two adjacent wires, starting from $1,\dots,n$ with a partition into classes of consecutive wires, such that the wires of a reversed block lie in different classes and no two of them have crossed before, and such that at the end every two wires in different classes have crossed. Sweep words up to the exchange of commuting reversals are the structures of arrangements of pseudolines with the same conventions, and every arrangement of lines gives one~\cite{Goodman,BLSWZ}. The definitions of frame, canonical form, and type extend to them, as does the change of the line at infinity, which is computed on the sphere that covers the projective plane.

\begin{proposition}\label{prop:enum}
The numbers of types of arrangements of $n$ pseudolines in the affine plane are $1$, $1$, $2$, $4$, $9$, $47$, $791$, $37\,830$ for $n=0,\dots,7$, and $4\,134\,940$ for $n=8$. The $4\,134\,940$ types for $n=8$ form $461\,054$ families under change of the line at infinity.
\end{proposition}

\begin{proof}
By computer: we generate all sweep words in a normal form with respect to the exchange of commuting reversals, for every ordered partition into classes that is minimal under cyclic shifts and reversal, reduce each to its canonical form, and count the distinct forms. For $n=8$, there are $43\,189\,413$ normal forms. The list of types for $n=8$ is closed under change of the line at infinity, and its orbits are the families.
\end{proof}

One of the families is the pencil of nine lines through a point, whose table is zero; the other $461\,053$ are the simple oriented matroids of rank three on nine elements up to isomorphism and reorientation, in agreement with~\cite{Finschi,FinschiFukuda,FMM}.

\section{Realizability}\label{sec:real}

\begin{proposition}\label{prop:real}
Every type of arrangement of at most seven pseudolines is the type of an arrangement of lines with integer coefficients. Of the $4\,134\,940$ types of arrangements of eight pseudolines, exactly $4\,132\,609$ are types of arrangements of lines. They form $460\,780$ families. Of these types, $4\,132\,604$ are realized by lines with integer coefficients, and the remaining five, which form one family, are realized over $\Q(\sqrt5)$ and not over $\Q$. The other $2331$ types form $274$ families.
\end{proposition}

\begin{proof}
For every type of arrangement of at most seven pseudolines and for $4\,132\,604$ types of eight pseudolines we give lines with integer coefficients; the canonical form of the structure of each arrangement is recomputed from the coefficients in exact arithmetic and compared with the type.

The remaining $2336$ types form $275$ families. One of them, with five types, is the family of Lemma~\ref{lem:sqrt5} below, which is realizable over a subfield of $\R$ exactly when the field contains $\sqrt5$: the tables of the configuration~\eqref{eq:sqrt5}, computed in $\Q(\sqrt5)$ for both roots, belong to this family. For each of the other $274$ families we give a biquadratic final polynomial in the sense of Bokowski and Richter~\cite{BokowskiRichter}. For an element $a$ and four others $b,c,d,e$, the Grassmann--Pl\"ucker relation $[abc][ade]-[abd][ace]+[abe][acd]=0$ holds, and the signs of its three terms are given by the table. If all three terms are nonzero, the one whose sign differs from that of the other two has the largest absolute value; if exactly one vanishes, the other two have equal absolute values. These are strict linear inequalities and linear equations between the logarithms of the absolute values of the nonzero brackets. For each of the $274$ families we give positive integer multiples of some of the inequalities and integer multiples of some of the equations that add up to $0>0$, which shows that the table of the family is not realizable; the sums are verified in integer arithmetic. Realizability is a property of the family, so none of the $2331$ types in these families is the type of an arrangement of lines.
\end{proof}

Apart from the pencil, the numbers of realizable and of nonrealizable families agree with those of Fukuda, Miyata, and Moriyama~\cite{FMM}, and the number $4\,132\,609$ of types with the value announced by Xia~\cite{Xia}.

\begin{lemma}\label{lem:sqrt5}
Let $\chi_5$ be a simple sign table on $\{0,\dots,8\}$ whose vanishing brackets are those of the triples contained in one of the sets
\[
027,\ 035,\ 046,\ 128,\ 136,\ 147,\ 245,\ 348,\ 5678,
\]
and suppose that $\chi_5$ is realizable. Then every configuration in $\Rsp(\chi_5)$ is the image of the configuration
\begin{equation}\label{eq:sqrt5}
\begin{gathered}
v_0=(1,0,0),\quad v_1=(0,1,0),\quad v_2=(0,0,1),\quad v_3=(1,1,1),\quad v_4=(a,b,1),\\
v_5=(a,b,b),\quad v_6=(1,b,1),\quad v_7=(a,0,1),\quad v_8=(0,a-b,a-1),
\end{gathered}
\end{equation}
with $b=a^2$ and $a^2+a-1=0$, under an invertible linear map and nonzero scalings of the vectors, and the root $a$ is the same for all configurations in $\Rsp(\chi_5)$; a realization with coordinates in a subfield of $\R$ exists if and only if the field contains $\sqrt5$. There are two reorientation classes of such tables, one for each root; they are exchanged by a relabeling, and the corresponding family consists of five types of arrangements of eight lines.
\end{lemma}

\begin{proof}
We regard the vectors as points of the projective plane. No three of the points $0,\dots,4$ are collinear, so a linear map and scalings bring $v_0,\dots,v_3$ to the vectors in~\eqref{eq:sqrt5} and $v_4$ to $(a,b,1)$. The points $7$, $5$, $6$, and $8$ are the intersections of the pairs of lines $(02,14)$, $(03,24)$, $(04,13)$, and $(12,34)$, which gives the other vectors in~\eqref{eq:sqrt5} up to scale. Then
\[
[v_5v_6v_7]=-b\,(ab-2a+1),\qquad [v_5v_6v_8]=(a^2-b)(b-1).
\]
Since $[v_0v_2v_4]=-b$ and $[v_0v_3v_4]=1-b$ are nonzero, the collinearity of the points $5,6,7,8$ gives $b=a^2$ and $a^3-2a+1=0$, and $a\ne1$ because $b\ne1$; hence $a^2+a-1=0$. The sign of the product $[v_1v_2v_7][v_0v_1v_7][v_0v_1v_3][v_1v_2v_3]$ is invariant under linear maps and under reorientation (since every index occurs an even number of times); for~\eqref{eq:sqrt5}, it equals $a$. Thus its sign in $\chi_5$ determines which of the two roots, $(\sqrt5-1)/2>0$ or $-(\sqrt5+1)/2<0$, occurs. The linear map and the scalings have coefficients in any field that contains the coordinates of the configuration, and so does $a$. For both roots all brackets other than those listed are nonzero, so both give simple tables; they are not reorientations of each other by the sign of the product above. A computation in $\Q(\sqrt5)$ shows that a relabeling exchanges their reorientation classes and that the nine choices of the line at infinity give five types.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(a) is Proposition~\ref{prop:real}. For part~(b), label two arrangements of the same type so that their labeled types agree, and let $\chi$ be the table of the first. If $\chi\ne0$, it is simple and realizable, so $\Rsp(\chi)$ is connected by Theorem~\ref{thm:connected}. In either case the arrangements are equivalent by Proposition~\ref{prop:bridge}. By Corollary~\ref{cor:bridge}, $a(8)$ is the number of types.
\end{proof}

By the same argument with Propositions~\ref{prop:enum} and~\ref{prop:real}, $a(n)$ is the number of types of arrangements of $n$ lines for all $n\le7$. That every type of at most seven pseudolines is realized by straight lines is in agreement with the theorem of Goodman and Pollack~\cite{GoodmanPollack} that arrangements of at most eight pseudolines in the projective plane are stretchable. Table~\ref{tab:summary} summarizes the counts for $n=8$.

\begin{table}[htbp]
\centering
\caption{Arrangements of eight lines: types, and families under change of the line at infinity.}\label{tab:summary}
\begin{tabular}{lrr}
\toprule
 & types & families\\
\midrule
arrangements of pseudolines & $4\,134\,940$ & $461\,054$\\
not stretchable & $2331$ & $274$\\
arrangements of lines & $4\,132\,609$ & $460\,780$\\
\quad with rational coordinates & $4\,132\,604$ & $460\,779$\\
\quad over $\Q(\sqrt5)$ only & $5$ & $1$\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}
Sequence A241600 of the On-Line Encyclopedia of Integer Sequences~\cite{OEIS} counts arrangements of $n$ lines in the affine plane, where two arrangements are considered the same ``if one can be continuously changed to the other while keeping all lines straight, without changing the multiplicity of intersection points, and without a line passing through an intersection point,'' and ``[t]urning over is also allowed.'' Parallel lines remain parallel, as the term for two lines shows, so this is the equivalence of Definition~\ref{def:equiv}, and the sequence is $a(n)$. Its terms are listed for $n\le7$, the last two contributed by Finschi. By Theorem~\ref{thm:main}(b), the next term is $a(8)=4\,132\,609$.
\end{remark}

\appendix

\section{Connectivity of realization spaces}\label{sec:conn}

This appendix contains the proof of Theorem~\ref{thm:connected}. For most configurations, some point can be deleted and put back in a way that depends continuously on the other points (Lemma~\ref{lem:anchor}), which reduces the claim to fewer points. For the others we take three lines of the configuration as coordinate lines. In the logarithms of the coordinates most of the conditions on the signs of the determinants are linear equations or convex inequalities (Lemma~\ref{lem:convex}), and the few remaining ones are imposed one at a time (Lemmas~\ref{lem:wall} and~\ref{lem:sides}), which leads to the same question for other sign tables. The outcome for a family is a certificate that is checked by exact computations with signs and integers and by lookups in the lists of Sections~\ref{sec:enum} and~\ref{sec:real} (Proposition~\ref{prop:cert}).

\subsection{Deleting a point}

Let $\chi$ be a simple sign table on $E$ and $e\in E$. Write $E'=E\setminus\{e\}$ and $\chi'$ for the restriction of $\chi$ to $E'$. For a fixed $v'\in\Rsp(\chi')$, the vectors $u$ for which $(v',u)\in\Rsp(\chi)$ are those with $\sgn[u\,v'_s\,v'_t]=\chi(e,s,t)$ for all $s,t\in E'$. These conditions are linear in $u$, so the set of such $u$, the \emph{cell} of $e$, is convex.

We consider two kinds of reference points for $e$. For $x,y,z,w\in E'$ and $v'\in(\R^3)^{E'}$ let
\[
p_{xy,zw}(v')=[v'_yv'_zv'_w]\,v'_x-[v'_xv'_zv'_w]\,v'_y,
\]
which spans the intersection of the planes spanned by $v'_x,v'_y$ and by $v'_z,v'_w$ when these are distinct. For $s,t\in E'$,
\begin{equation}\label{eq:three}
\begin{aligned}
{}[p_{xy,zw}\,v'_s\,v'_t]&=[yzw][xst]-[xzw][yst]\\
&=-[xyw][zst]+[xyz][wst]\\
&=[xyt][zws]-[xys][zwt].
\end{aligned}
\end{equation}
We say that $\chi'$ \emph{determines} the sign of $[p_{xy,zw}\,s\,t]$ to be $\sigma\in\{+,0,-\}$ if in one of the three expressions the two terms, with the brackets replaced by their signs in $\chi'$, are both $\ge0$ or both $\le0$, and $\sigma$ is the sign of their sum.

\begin{definition}\label{def:anchor}
An \emph{anchor} for $e$ is one of the following.
\begin{enumerate}
\item[(P)] A point $g\in E'$ and a sign $\varepsilon\in\{\pm1\}$ such that $\chi(e,s,t)=\varepsilon\,\chi(g,s,t)$ for all $s,t\in E'$ with $\chi(g,s,t)\ne0$.
\item[(X)] Distinct points $x,y,z,w\in E'$ with $\chi(y,z,w)$ and $\chi(x,z,w)$ not both zero, and a sign $\varepsilon\in\{\pm1\}$, such that for all distinct $s,t\in E'$ the table $\chi'$ determines the sign $\sigma(s,t)$ of $[p_{xy,zw}\,s\,t]$, and: if $\sigma(s,t)\ne0$ then $\chi(e,s,t)=\varepsilon\,\sigma(s,t)$; if $\sigma(s,t)=0$ then $\chi(x,y,s)=\chi(x,y,t)=0$ or $\chi(z,w,s)=\chi(z,w,t)=0$.
\end{enumerate}
\end{definition}

In case (P) the point $e$ lies on the same side as $g$, or as $-g$, of every line that does not pass through $g$. In case (X) it does so with respect to the intersection point of the lines $xy$ and $zw$, and no further line of the configuration passes through that point.

\begin{lemma}\label{lem:anchor}
Let $\chi$ be a simple realizable sign table on $E$, and let $e\in E$ have an anchor. Suppose that $\chi'$ is simple and $\Rsp(\chi')$ is connected. Then $\Rsp(\chi)$ is connected.
\end{lemma}

\begin{proof}
We construct continuous maps $a,d\colon\Rsp(\chi')\to\R^3$ and $\eta\colon\Rsp(\chi')\to\R_{>0}$ such that
\[
\varsigma(v')=\bigl(v',\ \varepsilon\,a(v')+\eta(v')\,d(v')\bigr)
\]
lies in $\Rsp(\chi)$ for every $v'\in\Rsp(\chi')$. Then $\varsigma$ is a continuous section of the projection $\Rsp(\chi)\to\Rsp(\chi')$, its image is connected, and every point of $\Rsp(\chi)$ is joined to a point of the image by a segment in a cell. Hence $\Rsp(\chi)$ is connected.

Fix a realization $\omega$ of $\chi$, and write brackets of indices for brackets of the vectors $v'$. We use repeatedly that if $s,t,s',t'$ lie on one line of $\chi'$, then $v'_s\times v'_t=\lambda\,v'_{s'}\times v'_{t'}$ with $\lambda\ne0$, and the sign of $\lambda$ is $\chi(s,t,q)\chi(s',t',q)$ for any $q$ off the line; the same holds in $\omega$ with the same sign, and taking the inner product with $\omega_e$ gives
\begin{equation}\label{eq:line}
\chi(e,s,t)=\sgn(\lambda)\,\chi(e,s',t').
\end{equation}

\emph{Case} (X). Let $a=p_{xy,zw}(v')$. By~\eqref{eq:three}, $\sgn[a\,s\,t]=\sigma(s,t)$ for all $v'\in\Rsp(\chi')$ and all $s,t$, and $a\ne0$. Choose $z'\in\{z,w\}$ with $\chi(x,y,z')\ne0$ and $x'\in\{x,y\}$ with $\chi(x',z,w)\ne0$, and let
\[
d=\chi(e,x,y)\chi(z',x,y)\,v'_{z'}+\chi(e,z,w)\chi(x',z,w)\,v'_{x'}.
\]
Then $\sgn[d\,x\,y]=\chi(e,x,y)$ and $\sgn[d\,z\,w]=\chi(e,z,w)$, because the second summand lies on the line $xy$ and the first on the line $zw$. Let $u=\varepsilon a+\eta d$ with $\eta>0$. If $\sigma(s,t)\ne0$, then $\sgn[u\,s\,t]=\varepsilon\sigma(s,t)=\chi(e,s,t)$ as soon as $\eta\,|[d\,s\,t]|<|[a\,s\,t]|$. If $\sigma(s,t)=0$, then $s$ and $t$ lie on the line $xy$ or on the line $zw$, say on $xy$; then $[a\,s\,t]=0$ and $[u\,s\,t]=\eta[d\,s\,t]=\eta\lambda[d\,x\,y]$ with $\lambda$ as above, so $\sgn[u\,s\,t]=\sgn(\lambda)\chi(e,x,y)=\chi(e,s,t)$ by~\eqref{eq:line}.

\emph{Case} (P). Let $a=v'_g$. The images $\bar s$ of the vectors $v'_s$, $s\in E'\setminus\{g\}$, in the plane $\R^3/\R v'_g$ are nonzero, and they are not all proportional because $\chi'$ is simple; we write $[\bar s\,\bar t]=[g\,s\,t]$. The same holds for $\omega$, where we also have the image $\bar e$ of $\omega_e$. If $\chi(g,e,s_0)=0$ for some $s_0\in E'\setminus\{g\}$, then in $\omega$ we have $\bar e=c\,\bar s_0$ with $c\ne0$, and we let $d=\sgn(c)\,v'_{s_0}$; the sign of $c$ is $\chi(g,e,q)\chi(g,s_0,q)$ for any $q$ with $\chi(g,s_0,q)\ne0$. Otherwise, in $\omega$, the ray of $\bar e$ lies in an open sector bounded by two of the rays spanned by the vectors $\pm\bar s$ and containing none of them: $\bar e=c_1\kappa_1\bar s_1+c_2\kappa_2\bar s_2$ with $c_1,c_2>0$ and signs $\kappa_1,\kappa_2\in\{\pm1\}$, where $\bar s_1$ and $\bar s_2$ are not proportional and no $\bar s$ is of the form $\alpha\kappa_1\bar s_1+\beta\kappa_2\bar s_2$ with $\alpha\beta>0$. Writing an arbitrary $\bar s$ as $\alpha\kappa_1\bar s_1+\beta\kappa_2\bar s_2$, we have $[\kappa_1\bar s_1\,\bar s]=\beta[\kappa_1\bar s_1\,\kappa_2\bar s_2]$ and $[\kappa_2\bar s_2\,\bar s]=-\alpha[\kappa_1\bar s_1\,\kappa_2\bar s_2]$, so the condition on the sector says that for every $s$ the numbers $\kappa_1[\bar s_1\,\bar s]$ and $\kappa_2[\bar s_2\,\bar s]$ are both $\ge0$ or both $\le0$; they are not both zero, and $[\bar e\,\bar s]=c_1\kappa_1[\bar s_1\,\bar s]+c_2\kappa_2[\bar s_2\,\bar s]$ has their common sign. These are statements about the signs $\chi(g,s_1,s)$, $\chi(g,s_2,s)$, and $\chi(g,e,s)$, so they hold for every $v'\in\Rsp(\chi')$ as well, and we let $d=\kappa_1v'_{s_1}+\kappa_2v'_{s_2}$. In both cases
\[
\sgn[g\,d\,s]=\chi(g,e,s)\qquad\text{for all }s\in E'\setminus\{g\}.
\]
Let $u=\varepsilon a+\eta d$ with $\eta>0$. If $\chi(g,s,t)\ne0$, then $\sgn[u\,s\,t]=\varepsilon\chi(g,s,t)=\chi(e,s,t)$ as soon as $\eta\,|[d\,s\,t]|<|[a\,s\,t]|$. If $t=g$, then $[u\,s\,g]=\eta[d\,s\,g]$ has the sign $\chi(e,s,g)$. If $g$ lies on the line $st$ and is distinct from $s$ and $t$, then $[u\,s\,t]=\eta[d\,s\,t]=\eta\lambda[d\,g\,s]$ with $\lambda$ as above, and $\sgn[u\,s\,t]=\sgn(\lambda)\chi(e,g,s)=\chi(e,s,t)$ by~\eqref{eq:line}.

In both cases the choices made in the definition of $d$ depend only on $\chi$, so $a$ and $d$ are continuous in $v'$, and
\[
\eta(v')=\tfrac12\min\Bigl\{\frac{|[a\,v'_s\,v'_t]|}{1+|[d\,v'_s\,v'_t]|}:\ s,t\in E',\ [a\,v'_s\,v'_t]\ne0\Bigr\}
\]
is continuous and positive, because the pairs $s,t$ in the minimum are the same for all $v'$.
\end{proof}

A simple sign table is a \emph{near-pencil} if all points but one lie on a line. For a near-pencil with $k\ge3$ points $s_1,\dots,s_k$ on the line, two of the points $s_i$ that span neighboring lines through the remaining point are anchors of type~(P) for each other, and deleting one of them leaves a near-pencil or three independent points. The realization space of the table of three independent vectors is a component of $\GL_3(\R)$. By induction, realization spaces of realizable near-pencils are connected.

\begin{proposition}\label{prop:anchor}
\begin{enumerate}
\item[(a)] The realization space of every realizable simple sign table on at most eight elements is connected.
\item[(b)] Of the $460\,780$ realizable families on nine elements, one is the pencil and one the near-pencil, and in $447\,945$ others some element $e$ has an anchor such that $\chi\setminus e$ is simple. The realization spaces of the tables of the near-pencil and of these $447\,945$ families are connected.
\end{enumerate}
\end{proposition}

\begin{proof}
By computer: for $m\le8$, every family of realizable simple tables on $m$ elements that is not a near-pencil has an element $e$ with an anchor, and its deletion is simple, because the table is not a near-pencil. Part~(a) follows by induction on $m$ from Lemma~\ref{lem:anchor}, starting from three independent vectors. Part~(b) follows from~(a) and Lemma~\ref{lem:anchor}. The search runs over the $4$, $9$, $47$, $791$, and $37\,830$ types of arrangements of $3,\dots,7$ lines and the $460\,780$ realizable families of Proposition~\ref{prop:real}.
\end{proof}

\subsection{Charts and convexity}

To treat the remaining families we work with tables in which some brackets are left unconstrained. A \emph{partial sign table} on $E$ is a map $\tau\colon E^3\to\{+,0,-,\free\}$ that is alternating on the triples where it is not $\free$ and invariant under permutations where it is $\free$; its realization space $\Rsp(\tau)$ consists of the $v\in(\R^3)^E$ with $\sgn[v_iv_jv_k]=\tau(i,j,k)$ whenever $\tau(i,j,k)\ne\free$. We call $\tau$ \emph{separating} if every two elements $i\ne j$ lie in a triple with $\tau(i,j,k)\in\{+,-\}$. If $\tau$ is separating, every configuration in $\Rsp(\tau)$ consists of vectors no two of which are proportional. All tables below are separating; this is part of every certificate.

\begin{definition}\label{def:chart}
A \emph{chart} for $\tau$ consists of three pairs $(a_i,b_i)$ of distinct elements, $i=1,2,3$, such that $\tau(p,a_i,b_i)\ne\free$ for all $p\in E$ and such that $\tau$ determines the sign $c$ of
\begin{equation}\label{eq:orient}
[n_1n_2n_3]=[a_2b_2b_3][a_1b_1a_3]-[a_2b_2a_3][a_1b_1b_3],\qquad n_i=v_{a_i}\times v_{b_i},
\end{equation}
to be nonzero, that is, the two terms of the expression, with the brackets replaced by their signs in $\tau$, are both $\ge0$ or both $\le0$ and not both zero, in this expression or in one of those obtained from it by permuting the three pairs cyclically or by expanding $n_2\times n_3$ along the pair $(a_2,b_2)$ instead of $(a_3,b_3)$.
\end{definition}

Thus the three lines $a_ib_i$ are in general position in every configuration in $\Rsp(\tau)$. A triangle $x,y,z$ with $\tau(x,y,z)\ne0,\free$ gives the chart with the pairs $(y,z)$, $(z,x)$, $(x,y)$, if $\tau$ is not $\free$ on the triples that contain two of its points. Given a chart, let
$\Rsp_c(\tau)$ be the set of all $u\in(\R^3)^E$ such that
\[
\sgn(u_{p,i})=\tau(p,a_i,b_i)\quad\text{and}\quad\sgn[u_pu_qu_r]=c\,\tau(p,q,r)\ \text{ whenever }\ \tau(p,q,r)\ne\free,
\]
where $u_{p,i}$ is the $i$-th coordinate of $u_p$.

\begin{lemma}\label{lem:chart}
$\Rsp(\tau)$ is connected if and only if $\Rsp_c(\tau)$ is connected, and empty if and only if $\Rsp_c(\tau)$ is empty.
\end{lemma}

\begin{proof}
For $v\in\Rsp(\tau)$ let $N(v)$ be the matrix with rows $n_1,n_2,n_3$; by~\eqref{eq:orient} and our assumption, $\sgn\det N(v)=c$. The configuration $u=N(v)v$ has coordinates $u_{p,i}=[v_pv_{a_i}v_{b_i}]$ and brackets $[u_pu_qu_r]=\det N(v)\,[v_pv_qv_r]$, so $u\in\Rsp_c(\tau)$. Conversely, let $u\in\Rsp_c(\tau)$, and let $h$ be any matrix with $\sgn\det h=c$. Then $v=hu$ lies in $\Rsp(\tau)$. The vectors $u_{a_i}$ and $u_{b_i}$ have vanishing $i$-th coordinate, so $u_{a_i}\times u_{b_i}=\nu_ie_i$, and $N(u)=\mathrm{diag}(\nu_1,\nu_2,\nu_3)$. Since $N(hu)=\det(h)\,N(u)\,h^{-1}$, we get $N(v)v=\det(h)\,\mathrm{diag}(\nu)\,u$, and comparing the signs of the coordinates of this configuration and of $u$ shows $\det(h)\nu_i>0$ (for each $i$, some coordinate $u_{p,i}$ is nonzero because $N(v)$ is invertible and the vectors $v_p$ span $\R^3$). Hence the continuous map $(\Delta,v)\mapsto \Delta\,N(v)v$ from $\R_{>0}^3\times\Rsp(\tau)$, with $\Delta$ a positive diagonal matrix, has image in $\Rsp_c(\tau)$ and is onto; and the continuous map $(h,u)\mapsto hu$ from $\{h:\sgn\det h=c\}\times\Rsp_c(\tau)$ to $\Rsp(\tau)$ is onto. The domain of the first map is connected if $\Rsp(\tau)$ is, and that of the second is connected if $\Rsp_c(\tau)$ is.
\end{proof}

Let $I$ be the set of pairs $(p,i)$ with $\tau(p,a_i,b_i)\ne0$. The map $u\mapsto(\log|u_{p,i}|)_{(p,i)\in I}$ identifies the set of $u$ with the prescribed signs of the coordinates with $\R^I$, and under this identification every bracket becomes a function
\begin{equation}\label{eq:exp}
D_{pqr}(\lambda)=[u_pu_qu_r]=\sum_{\pi}\pm\exp(\mu_\pi\cdot\lambda),\qquad\lambda\in\R^I,
\end{equation}
where the sum is over the permutations $\pi$ of $\{1,2,3\}$ for which $u_{p,\pi(1)}u_{q,\pi(2)}u_{r,\pi(3)}$ is not identically zero, the vector $\mu_\pi\in\{0,1\}^I$ is the indicator of the three coordinates involved, and the signs are determined by $\tau$. Let $S(\tau)\subset\R^I$ be the image of $\Rsp_c(\tau)$: the set of $\lambda$ with $\sgn D_{pqr}(\lambda)=c\,\tau(p,q,r)$ for all triples on which $\tau\ne\free$.

Let $W\subset\R^I$ be a linear subspace. Two terms of~\eqref{eq:exp} agree on $W$ if $\mu_\pi-\mu_{\pi'}$ is orthogonal to $W$. Adding the signs of the terms in each class, we obtain the \emph{reduced form} $D_{pqr}|_W=\sum_\kappa c_\kappa\exp(\mu_\kappa\cdot\lambda)$ with nonzero integers $c_\kappa$ and exponents that are pairwise different on $W$. We call the classes with $c\,\tau(p,q,r)\,c_\kappa>0$ \emph{helping} and the others \emph{opposing} when $\tau(p,q,r)\in\{+,-\}$.

\begin{definition}\label{def:settled}
Given a chart for $\tau$, the \emph{settled} triples and a subspace $W$ are defined by the following procedure. Start with $W=\R^I$ and no settled triples. Go through the triples $\{p,q,r\}$ with $\tau(p,q,r)\ne\free$ that are not settled, in lexicographic order, and apply the first of the rules \textup{(S1)} to \textup{(S3)} that applies to the reduced form of $D_{pqr}$ on the current $W$; repeat until a pass settles nothing. Then do the same with rule \textup{(S4)}.
\begin{enumerate}
\item[(S1)] If $\tau(p,q,r)\ne0$ and there is at most one helping class or no opposing class, settle the triple.
\item[(S2)] If $\tau(p,q,r)=0$ and there is no class with $c_\kappa>0$ or no class with $c_\kappa<0$, settle the triple.
\item[(S3)] If $\tau(p,q,r)=0$ and there is exactly one class with $c_\kappa>0$ and exactly one with $c_\kappa<0$, settle the triple; if the two coefficients are $c_\kappa=-c_{\kappa'}$, replace $W$ by its intersection with $\{\lambda:\mu_\kappa\cdot\lambda=\mu_{\kappa'}\cdot\lambda\}$.
\item[(S4)] If $\tau(p,q,r)\in\{+,-\}$ and there is a settled triple $(x,y,z)$ with $\tau(x,y,z)\in\{+,-\}$ such that, in the identity
\[
[xyz][pqr]=[pyz][xqr]+[xpz][yqr]+[xyp][zqr],
\]
all six brackets on the right are settled or have a repeated index, and the three products of their signs in $\tau$ are all $\ge0$ or all $\le0$ and not all zero, settle the triple. The same applies with $p,q,r$ permuted cyclically.
\end{enumerate}
The triples with $\tau\ne\free$ that are not settled at the end are the \emph{leftover} triples. The order of the procedure is fixed only to make this notion well defined; Lemma~\ref{lem:convex} below holds for any order. A triple $(p,a_i,b_i)$ is never leftover: its bracket has at most two terms, and none if $\tau(p,a_i,b_i)=0$, because the $i$-th coordinates of $u_{a_i}$ and $u_{b_i}$ vanish, so it is settled by \textup{(S1)} or \textup{(S2)}. Hence, if $\tau'$ is obtained from $\tau$ by changing the values on leftover triples, the chart is also a chart for $\tau'$, with the same $c$ and $I$.
\end{definition}

\begin{lemma}\label{lem:convex}
Let $V\subset\R^I$ be the set of solutions of the equations $D_{pqr}=0$ for the triples settled by rule~\textup{(S3)}, and let $C\subset\R^I$ be the set of $\lambda$ that satisfy the conditions $\sgn D_{pqr}(\lambda)=c\,\tau(p,q,r)$ of all settled triples. Then $V$ is an affine subspace contained in the final $W$ or is empty, $C$ is a convex subset of $V$ that is open in $V$, and
\[
S(\tau)=\{\lambda\in C:\ \sgn D_T(\lambda)=c\,\tau(T)\ \text{for all leftover triples }T\}.
\]
In particular, if there are no leftover triples, then $\Rsp(\tau)$ is connected or empty.
\end{lemma}

\begin{proof}
Let $W_k$ be the subspace and $V_k$ the solution set of the equations of the triples settled by~(S3) after $k$ steps. By induction, $V_k$ is an affine subspace of $W_k$ or empty: when a triple is settled by~(S3), its equation on $W_k\supset V_k$ reads $c_\kappa\exp(\mu_\kappa\cdot\lambda)=|c_{\kappa'}|\exp(\mu_{\kappa'}\cdot\lambda)$, which is the affine equation $(\mu_\kappa-\mu_{\kappa'})\cdot\lambda=\log(|c_{\kappa'}|/c_\kappa)$, and if the coefficients agree up to sign its solutions lie in the new subspace. Now consider the condition of a settled triple on $V$, using the reduced form on the subspace $W_k\supset V$ at the time when it was settled. Under~(S1) with one helping class, the condition is $|c_\kappa|\exp(\mu_\kappa\cdot\lambda)>\sum_j|c_j|\exp(\mu_j\cdot\lambda)$, that is, $\log\sum_j|c_j/c_\kappa|\exp((\mu_j-\mu_\kappa)\cdot\lambda)<0$; the function on the left is convex~\cite[Section~3.1.5]{BoydVandenberghe}, so the condition defines an open convex subset of $V$. Under~(S1) with no helping class, the condition holds nowhere; with helping classes and no opposing class, it holds on all of $V$. Under~(S2), the condition holds on all of $V$ if there are no classes at all, and nowhere otherwise. Under~(S3) it holds on $V$. So the conditions of the triples settled by (S1), (S2), and (S3) define a convex set $C_0\subset V$, open in $V$. Under~(S4), on the set where the conditions of the triples settled earlier hold, the three terms on the right of the identity have the signs given by $\tau$ and do not cancel, so the sign of $D_{pqr}$ is constant there, and the condition holds everywhere or nowhere on it. By induction on the order in which the triples are settled, $C$ is $C_0$ or empty. The description of $S(\tau)$ is its definition, and the last statement follows from Lemma~\ref{lem:chart}.
\end{proof}

\subsection{Leftover brackets}

Let $A$ be a subset of an affine space $V$ and $f\colon V\to\R$ a continuous function. We say that $f$ \emph{changes sign at its zeros in} $A$ if every point of $A$ with $f=0$ is a limit of points of $A$ with $f>0$ and of points of $A$ with $f<0$.

\begin{lemma}[Wall]\label{lem:wall}
Let $A$ be a connected open subset of an affine space $V$, and $f\colon V\to\R$ a smooth function whose differential does not vanish at the points of $Z=A\cap\{f=0\}$. If $Z$ is connected or empty, then $A\cap\{f>0\}$ is connected or empty.
\end{lemma}

\begin{proof}
Let $A^+=A\cap\{f>0\}$. If $Z$ is empty, $A$ is the disjoint union of the open sets $A^+$ and $A\cap\{f<0\}$, so $A^+$ is $A$ or empty. Let $Z$ be nonempty and connected, and suppose that $A^+=U_1\cup U_2$ with $U_1,U_2$ disjoint, open, and nonempty. The closure of $U_i$ in $A$ meets $Z$: otherwise it would be contained in $A^+$, hence equal to $U_i$, and $U_i$ would be open and closed in $A$ and different from $A$. By the implicit function theorem, every $z\in Z$ has a neighborhood $B_z$ in $A$ such that $B_z\cap A^+$ is nonempty and connected, and hence contained in one of the sets, say $U_{i(z)}$. For $z'\in Z\cap B_z$, the set $B_z\cap B_{z'}\cap A^+$ is nonempty, so $i(z')=i(z)$; thus $i$ is locally constant on $Z$, hence constant, say equal to $1$. But a point $z$ of $Z$ in the closure of $U_2$ has $B_z\cap U_2\ne\emptyset$, a contradiction.
\end{proof}

\begin{lemma}[Two sides]\label{lem:sides}
Let $C$ be a convex subset of an affine space and $f\colon C\to\R$ a continuous function that changes sign at its zeros in $C$. If $C\cap\{f>0\}$ and $C\cap\{f<0\}$ are connected or empty, then $Z=C\cap\{f=0\}$ is connected or empty.
\end{lemma}

\begin{proof}
Write $C^\pm=C\cap\{\pm f>0\}$. If one of them is empty, then $Z$ is empty, since every point of $Z$ is a limit of points of both. Suppose that $C^+$ and $C^-$ are connected and that $Z=Z_1\cup Z_2$ with $Z_1,Z_2$ disjoint, nonempty, and closed in $Z$ (hence closed in $C$). Fix a Euclidean metric on the affine space, let $\delta_i(\lambda)$ be the distance from $\lambda$ to $Z_i$, and let $g=(\delta_2-\delta_1)/(\delta_1+\delta_2)$, a continuous function on $C$ with $g=1$ on $Z_1$ and $g=-1$ on $Z_2$. The map $F=(f,g)\colon C\to\R^2$ does not take the value $0$. Since $C$ is convex, $F$ has a continuous argument $\alpha\colon C\to\R$, with $F=|F|(\cos\alpha,\sin\alpha)$. On the connected set $C^+$ we have $\cos\alpha>0$, so after subtracting a multiple of $2\pi$ we have $|\alpha|<\pi/2$ on $C^+$; on $C^-$ there is an integer $m$ with $\pi/2<\alpha-2\pi m<3\pi/2$. A point $z_1\in Z_1$ has $\alpha(z_1)\in\pi/2+2\pi\Z$; it is a limit of points of $C^+$, so $\alpha(z_1)=\pi/2$, and a limit of points of $C^-$, so $m=0$. A point $z_2\in Z_2$ has $\alpha(z_2)\in-\pi/2+2\pi\Z$ and is a limit of points of $C^+$, so $\alpha(z_2)=-\pi/2$; but it is also a limit of points of $C^-$, where $\alpha>\pi/2$. This is a contradiction.
\end{proof}

We give two criteria for the hypotheses on $f$ in these lemmas, for $f=D_T$ with $T$ a triple.

\begin{definition}\label{def:mobile}
Let $\tau$ be a partial sign table and $T=\{p,q,r\}$ a triple. For a table $\tau^\circ$ that agrees with $\tau$ except that $\tau^\circ(T)\in\{+,-\}$, let $\Lambda_p$ be the set of all $x\ne p$ with $\tau^\circ(p,x,y)=0$ for some $y\notin\{p,x\}$. We call $T$ \emph{mobile} in $\tau$ if for one of its points $p$, with $T=\{p,q,r\}$, we have $\tau^\circ(p,x,y)=0$ for all distinct $x,y\in\Lambda_p$, and either $\Lambda_p$ is empty or $\tau(x,q,r)\in\{+,-\}$ for some $x\in\Lambda_p$.
\end{definition}

Thus the vanishing brackets of $\tau$ containing $p$, other than $T$ itself, are those of the triples on one line through $p$, or there are none, and some point of that line is required to be off the line $qr$.

\begin{lemma}\label{lem:mobile}
Let $\tau$ be separating with $\tau(T)=0$, and let $T$ be mobile in $\tau$. Let $\tau^\free$ agree with $\tau$ except that $\tau^\free(T)=\free$. For every $v\in\Rsp(\tau)$ there are a vector $y\in\R^3$ and a number $\gamma\ne0$ such that the configuration $v^t$ obtained from $v$ by replacing $v_p$ with $v_p+ty$ lies in $\Rsp(\tau^\free)$ for all small $|t|$, and $[v^t_pv^t_qv^t_r]=\gamma t$.
\end{lemma}

\begin{proof}
If $\Lambda_p$ is empty, no bracket containing $p$ other than $T$ is required to vanish, and we take any $y$ with $[y\,v_q\,v_r]\ne0$; this is possible because $v_q$ and $v_r$ are not proportional. Otherwise let $y=v_x$ with $x\in\Lambda_p$ and $\tau(x,q,r)\in\{+,-\}$, so that $\gamma=[v_xv_qv_r]\ne0$. For $x'\in\Lambda_p$ the vector $v_{x'}$ lies in the plane spanned by $v_p$ and $v_x$, which are not proportional; so does $v_p+tv_x$, and the brackets of $p$ with two points of $\Lambda_p$ remain zero. The brackets that are required to be nonzero remain so for small $|t|$, and those that do not contain $p$ do not change.
\end{proof}

The second criterion uses the reduced form. Let a chart be given, with the space $V$ of Lemma~\ref{lem:convex}, and let $V_0\subset\R^I$ be the subspace of vectors orthogonal to $\mu_\kappa-\mu_{\kappa'}$ for every triple settled by~(S3), with $\mu_\kappa$ and $\mu_{\kappa'}$ the exponents of any terms in its two classes; it is the direction space of $V$ when $V$ is nonempty, and it is contained in the final $W$; so, by induction on the order of settling, it does not depend on the choice of the terms.

\begin{lemma}\label{lem:monotone}
Let $T$ be a triple with reduced form $D_T|_W=\sum_\kappa c_\kappa\exp(\mu_\kappa\cdot\lambda)$ on the final $W$. If $y\in V_0$ satisfies $c_\kappa\,(\mu_\kappa\cdot y)\ge0$ for all $\kappa$, with strict inequality for some $\kappa$, then the derivative of $D_T$ in the direction $y$ is positive at every point of $V$.
\end{lemma}

\begin{proof}
For $\lambda\in V$ the line $\lambda+ty$ lies in $V\subset W$, and the derivative of $D_T$ along it is $\sum_\kappa c_\kappa(\mu_\kappa\cdot y)\exp(\mu_\kappa\cdot\lambda)>0$.
\end{proof}

Now let a chart for a separating table $\tau$ have leftover triples $T_1,\dots,T_k$, in some order, and write $f_j=D_{T_j}$. We use the notation of Lemma~\ref{lem:convex}.

\begin{lemma}\label{lem:steps}
\begin{enumerate}
\item[(a)] Suppose that $\tau(T_j)\in\{+,-\}$ for all $j$. For $j=1,\dots,k$ let $\tau_j$ be the table that agrees with $\tau$ except that $\tau_j(T_j)=0$ and $\tau_j(T_i)=\free$ for $i>j$. Suppose that each $\tau_j$ is separating, that $\Rsp(\tau_j)$ is connected or empty, and that $T_j$ is mobile in $\tau_j$ or $f_j$ has a direction $y$ as in Lemma~\ref{lem:monotone}. Then $\Rsp(\tau)$ is connected or empty.
\item[(b)] Suppose that $k=1$ and $\tau(T_1)=0$, and let $\tau^+$ and $\tau^-$ agree with $\tau$ except that $\tau^\pm(T_1)=\pm$. If $\Rsp(\tau^+)$ and $\Rsp(\tau^-)$ are connected or empty, and $T_1$ is mobile in $\tau$ or $f_1$ has a direction $y$ as in Lemma~\ref{lem:monotone}, then $\Rsp(\tau)$ is connected or empty.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the remark at the end of Definition~\ref{def:settled}, the chart is a chart for each $\tau_j$. Let $A_0=C$ and $A_j=A_{j-1}\cap\{\sgn f_j=c\,\tau(T_j)\}$, so that $A_k=S(\tau)$ by Lemma~\ref{lem:convex}; each $A_j$ is open in $V$. The set $Z_j=A_{j-1}\cap\{f_j=0\}$ is $S(\tau_j)$: the conditions of $\tau_j$ are those of the settled triples of $\tau$, which define $C$, those of $T_1,\dots,T_{j-1}$, and $f_j=0$. By Lemma~\ref{lem:chart}, $Z_j$ is connected or empty. We claim that the differential of $f_j$ on $V$ does not vanish on $Z_j$. With a direction $y$ this is Lemma~\ref{lem:monotone}. If $T_j$ is mobile in $\tau_j$, let $\lambda\in Z_j$ correspond to $u\in\Rsp_c(\tau_j)$, fix a matrix $h$ with $\sgn\det h=c$, let $v=hu\in\Rsp(\tau_j)$, let $v^t$ be the configurations of Lemma~\ref{lem:mobile}, and let $\lambda^t$ be the image of $\Delta\,N(v^t)v^t$ in $\R^I$, where the positive diagonal matrix $\Delta$ is chosen with $\Delta\,N(v)v=u$, as in the proof of Lemma~\ref{lem:chart}. The curve $\lambda^t$ is smooth, starts at $\lambda$, and satisfies every equation that holds on $V$, because the settled brackets that vanish in $\tau$ vanish along $v^t$; moreover, $f_j(\lambda^t)$ is the product of $[v^t_pv^t_qv^t_r]=\gamma t$ and a factor that is smooth and nonzero. Thus the derivative of $f_j$ along the curve at $t=0$ is nonzero. By Lemma~\ref{lem:wall}, applied to $f_j$ or $-f_j$, if $A_{j-1}$ is connected or empty, so is $A_j$; and $A_0=C$ is convex.

(b) Here $S(\tau)=C\cap\{f_1=0\}$ and $S(\tau^\pm)=C\cap\{\pm c f_1>0\}$. We apply Lemma~\ref{lem:sides} to $C$ and $f_1$. With a direction $y$, the function $f_1$ is strictly increasing along the lines $\lambda+ty$, which stay in $C$ for small $|t|$ because $C$ is open in $V$. If $T_1$ is mobile, the curve $\lambda^t$ constructed in~(a) lies in $C$ for small $|t|$, and $f_1$ has opposite signs on it for $t>0$ and $t<0$. In both cases $f_1$ changes sign at its zeros in $C$.
\end{proof}

\begin{lemma}[Gluing]\label{lem:glue}
Let $\tau$ be a separating partial sign table with unconstrained triples $U_1,\dots,U_m$. For $\alpha\in\{+,0,-\}^m$, let $\tau_\alpha$ be the sign table with $\tau_\alpha(U_i)=\alpha_i$ that agrees with $\tau$ elsewhere, and let $P$ be the set of $\alpha$ for which $\Rsp(\tau_\alpha)$ is nonempty. Suppose that $\Rsp(\tau_\alpha)$ is connected for all $\alpha\in P$, and that the graph on $P$ is connected in which $\alpha$ and $\beta$ are joined if they differ in exactly one entry $i$, with $\alpha_i=0$, and $U_i$ is mobile in $\tau_\alpha$. Then $\Rsp(\tau)$ is connected or empty.
\end{lemma}

\begin{proof}
The space $\Rsp(\tau)$ is the disjoint union of the sets $\Rsp(\tau_\alpha)$, $\alpha\in P$. If $\alpha$ and $\beta$ are joined, with $\alpha_i=0$, then by Lemma~\ref{lem:mobile} a point of $\Rsp(\tau_\alpha)$ is a limit of points of $\Rsp(\tau_\beta)$, so the union of these two connected sets is connected. The claim follows by induction along a spanning tree of the graph.
\end{proof}

\subsection{Certificates}

Let $\mathcal F$ be the set of the $460\,780$ realizable families on nine elements, including the pencil, whose table is not separating, and $\mathcal K\subset\mathcal F$ a set of families whose realization spaces are known to be connected. A \emph{certificate} over $\mathcal K$ for a separating partial sign table $\tau$ on nine elements is one of the following.
\begin{enumerate}
\item[(C1)] A chart for $\tau$ without leftover triples.
\item[(C2)] A chart for $\tau$, an order $T_1,\dots,T_k$ of its leftover triples, all with $\tau(T_j)\in\{+,-\}$, for each $j$ a certificate over $\mathcal K$ for the table $\tau_j$ of Lemma~\ref{lem:steps}(a), and for each $j$ such that $T_j$ is not mobile in $\tau_j$ an integer vector $y$ as in Lemma~\ref{lem:monotone}.
\item[(C3)] A chart for $\tau$ with exactly one leftover triple $T_1$, with $\tau(T_1)=0$, certificates over $\mathcal K$ for the tables $\tau^+$ and $\tau^-$ of Lemma~\ref{lem:steps}(b), and an integer vector $y$ as in Lemma~\ref{lem:monotone} if $T_1$ is not mobile in $\tau$.
\item[(C4)] If $\tau$ has no unconstrained triple: the statement that $\tau$ does not belong to any family in $\mathcal F$.
\item[(C5)] If $\tau$ has no unconstrained triple: the statement that $\tau$ belongs to a family in $\mathcal K$.
\item[(C6)] If $\tau$ has unconstrained triples: the set $P$ of those $\alpha$ for which $\tau_\alpha$ belongs to a family in $\mathcal F$, provided that all these families are in $\mathcal K$ and the graph of Lemma~\ref{lem:glue} on $P$ is connected.
\end{enumerate}

\begin{proposition}\label{prop:cert}
If a separating partial sign table $\tau$ on nine elements has a certificate over $\mathcal K$, then $\Rsp(\tau)$ is connected or empty.
\end{proposition}

\begin{proof}
By induction on the certificate. Case~\textup{(C1)} follows from Lemma~\ref{lem:convex}, and cases~\textup{(C2)} and~\textup{(C3)} follow from Lemma~\ref{lem:steps}. For~\textup{(C4)} and~\textup{(C5)}, a configuration in $\Rsp(\tau)$ consists of nine vectors no two of which are proportional, because $\tau$ is separating, and its table is $\tau$; so if $\Rsp(\tau)$ is nonempty, then $\tau$ is simple and realizable and belongs to a family in $\mathcal F$, and its realization space is homeomorphic to that of any table in the family. For~\textup{(C6)}, the same argument applies to each $\tau_\alpha$, which is separating because $\tau$ is, and shows that the set $P$ of the certificate is the set $P$ of Lemma~\ref{lem:glue}.
\end{proof}

The membership in~(C4), (C5), and~(C6) is decided by reconstructing a structure in the sense of Section~\ref{sec:enum} from the table, for each of the at most $16$ reorientations that fix the sign of the last element and put the brackets with the last element in the form they have for lines $(m_i,-1,q_i)$ (or $(m_i,1,q_i)$ after reflecting the plane, the convention used in the accompanying code), and by looking up its family in the lists of Propositions~\ref{prop:enum} and~\ref{prop:real}. A realizable table has such a structure, by the argument in Section~\ref{sec:enum}, and all structures found for it belong to its family; the accompanying code documents the procedure.

\begin{proposition}\label{prop:rest}
Let $\mathcal K_0$ be the set of the $447\,946$ families of Proposition~\ref{prop:anchor}(b) other than the pencil, namely the near-pencil and the $447\,945$ families with an anchor. The remaining $12\,832$ families in $\mathcal F$, other than the pencil and the family of Lemma~\ref{lem:sqrt5}, can be ordered as $F_1,\dots,F_{12\,832}$ so that a table of $F_i$ has a certificate over $\mathcal K_0\cup\{F_1,\dots,F_{i-1}\}$ for every $i$. Consequently their realization spaces are connected.
\end{proposition}

\begin{proof}
By computer. The certificates are found by a search over charts, in rounds: a certificate found in one round refers only to families in $\mathcal K_0$ and to families certified in earlier rounds. There are twelve rounds, for the families with $11,10,\dots,0$ vanishing brackets. The certificates are verified by a second program, which recomputes every step from the definitions above; the two programs share only the decoding of a family into its sign table and the membership test described before the proposition, and the second program takes the lists of families of Propositions~\ref{prop:enum}, \ref{prop:real}, and~\ref{prop:anchor} as given. In total, the certificates consist of $43\,526$ steps, with at most four leftover triples in a chart and at most three unconstrained triples in a table; a direction $y$ is used for $84$ leftover triples, and all others are mobile. Connectivity follows from Proposition~\ref{prop:cert} by induction on $i$; the realization space of a realizable table is nonempty.
\end{proof}

\begin{lemma}\label{lem:sqrt5conn}
The realization space of a table $\chi_5$ as in Lemma~\ref{lem:sqrt5} is connected.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sqrt5}, the configurations in $\Rsp(\chi_5)$ are all equivalent to one configuration $v$ under linear maps $g$ and nonzero scalings $\lambda$. Such a pair $(g,\lambda)$ preserves the table if and only if $\det(g)\lambda_i\lambda_j\lambda_k>0$ whenever $\chi_5(i,j,k)\ne0$. Any two indices $i,j$ lie in triples $ikl$ and $jkl$ of this kind, so all $\lambda_i$ have the same sign, which is the sign of $\det g$. The pair $(-g,-\lambda)$ acts in the same way as $(g,\lambda)$, so $\Rsp(\chi_5)$ is an orbit of the connected group $\GL_3^+(\R)\times\R_{>0}^9$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:connected}}

\begin{proof}[Proof of Theorem~\ref{thm:connected}]
A realizable oriented matroid of rank three is given by a realizable sign table $\chi\ne0$, and its realization space is $\Rsp(\chi)$, or the quotient of $\Rsp(\chi)$ by the scalings of the vectors and the linear maps of positive determinant; the quotient of a connected space is connected. If $\chi$ is not simple, then some elements are zero vectors or proportional to others in every realization; removing the zero vectors and all but one vector from each class of proportional vectors gives a simple table, and $\Rsp(\chi)$ is the product of the realization space of that table with factors $\{0\}$ and with one half-line for each removed proportional vector. We may therefore assume that $\chi$ is simple. On at most eight elements the claim is Proposition~\ref{prop:anchor}(a). On nine elements, the $460\,779$ families of simple realizable tables are those of Proposition~\ref{prop:real} other than the pencil, and they are covered by Proposition~\ref{prop:anchor}(b), Proposition~\ref{prop:rest}, and Lemma~\ref{lem:sqrt5conn}: $447\,946+12\,832+1=460\,779$.
\end{proof}

\begin{remark}
The charts of Definition~\ref{def:chart} give more than connectivity when there are no leftover triples: the set $S(\tau)$ is then convex. For $2757$ of the $12\,832$ families of Proposition~\ref{prop:rest} the certificate is of this kind. We do not know whether all realization spaces of oriented matroids of rank three on nine elements are contractible.
\end{remark}

\section*{Acknowledgments}

The author expresses gratitude for the contributions of Claude Fable 5.2.

\end{document}